\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@plain{\@setpar{\if@newlist\else{\@@par}\nobreak\fi}}
\renewcommand{\section}{\Needspace{6\baselineskip}\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother
\newcommand{\keeptogether}{\interlinepenalty=10000\predisplaypenalty=10000\postdisplaypenalty=10000\relax}
\AtBeginEnvironment{theorem}{\keeptogether}
\AtBeginEnvironment{lemma}{\keeptogether}
\AtBeginEnvironment{proposition}{\keeptogether}
\AtBeginEnvironment{corollary}{\keeptogether}

\newcommand{\K}{\mathbb K}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\B}{\mathcal B_1}
\newcommand{\WOT}{\mathrm{WOT}}
\newcommand{\SOT}{\mathrm{SOT}}
\newcommand{\SOTs}{\mathrm{SOT}^*}
\newcommand{\SOTd}{\mathrm{SOT}_*}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}

\hypersetup{pdftitle={Similar operator topologies on the contractions of l\_p for p different from 2},pdfauthor={David
Turturean}}

\begin{document}

\title[Similar operator topologies on the contractions of $\ell_p$]{Similar operator topologies\\ on the contractions of $\boldsymbol{\ell_p}$ for $\boldsymbol{p\ne2}$}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
Let $1<p<\infty$ and $p\ne2$. We prove that on the set of contractions of real or complex $\ell_p$ all topologies between
the weak and the strong$^*$ operator topology are similar, that is, have the same dense sets and hence the same comeager
sets. This answers a question of Grivaux, Matheron and Menet, who proved the cases of real $\ell_3$ and real $\ell_{3/2}$.
They reduced the question to showing that, for $p>2$ and for the strong operator topology, there is a dense set of
contractions $T$ for which the vectors $x$ with $\norm{Tx}=\norm x$ span a dense subspace. We prove this. By a result of
Kan, such $T$ are extreme points of the set of contractions, and it follows that the extreme points form a comeager set.
\end{abstract}

\maketitle

\section*{AI disclosure}

The theorems of this paper and their proofs were obtained using \mbox{GPT-6.3-Astra}. The text was written by Claude
Opus~5.6, which also added parts (c) and (e) of Corollary~\ref{cor:typical}. David Turturean is responsible for the paper.

\linespread{1.08}\selectfont

\section{Introduction}\label{sec:intro}

Let $\K$ be $\mathbb R$ or $\mathbb C$, let $1<p<\infty$, and let $X=\ell_p$ be the space of $p$-summable sequences in
$\K$. A \emph{contraction} is a linear operator of norm at most $1$ between two normed spaces, and $\B(X)$ is the set of all
contractions of $X$ into itself.

The \emph{weak operator topology} $\WOT$ on $\B(X)$ is the topology of pointwise weak convergence, and the \emph{strong
operator topology} $\SOT$ is the topology of pointwise norm convergence.

In the \emph{dual strong operator topology} $\SOTd$, a net $T_\nu$ converges to $T$ if and only if $T_\nu^*y\to T^*y$ in
norm for every $y\in X^*$. The \emph{strong$^*$ operator topology} $\SOTs$ is the coarsest topology that is finer than
$\SOT$ and $\SOTd$. Convergence for $\SOTs$ is pointwise norm convergence of the operators and of their adjoints. The
topology $\WOT$ is coarser than the other three.

A subset of a topological space is \emph{meager} if it is a countable union of nowhere dense sets, and \emph{comeager} if
its complement is meager. A property of contractions is \emph{typical} for a topology on $\B(X)$ if the contractions with
this property form a comeager set, and we then say that a typical contraction for this topology has the property.

For each of the four topologies, $\B(X)$ is a Polish space, that is, separable and completely metrizable
\cite[p.~2]{GMM2}, and comeager sets are dense by the Baire category theorem.

Whether a property is typical can depend on the topology. Eisner proved that on complex $\ell_2$ a typical contraction for
$\WOT$ is unitary \cite{Eisner}, and Eisner and M\'atrai proved that a typical contraction for $\SOT$ is unitarily
equivalent to the backward shift of infinite multiplicity \cite[Theorem~5.2]{EM}, hence not unitary.

\noindent\begin{minipage}[t]{\textwidth}
\setlength{\parindent}{\normalparindent}\linespread{1.08}\selectfont
\indent For $p\ne2$ Grivaux, Matheron and Menet asked:
\begin{center}
\setlength{\fboxsep}{7pt}%
\fbox{\begin{minipage}{0.86\textwidth}
\textbf{Question 1.1 of \cite{GMM2}.} ``Let $X$ be a real or complex $\ell_p$-space, with $1<p\ne2<\infty$. Is it true
that the four topologies $\WOT$, $\SOT$, $\SOTd$, and $\SOTs$ on $\B(\ell_p)$ have the same comeager sets?''
\end{minipage}}
\end{center}
\end{minipage}
\vspace{5pt}

Two topologies on a set are called \emph{similar} if they have the same dense sets \cite{BFKT,GMM2}. Similar topologies have
the same comeager sets \cite[Lemma~2.1]{GMM2}.

For $p>2$ Grivaux, Matheron and Menet proved that $\SOT$ is similar to $\SOTs$ and that $\WOT$ is similar to $\SOTd$, and
for $p<2$ that $\SOTd$ is similar to $\SOTs$ and that $\WOT$ is similar to $\SOT$ \cite[Theorem~1.2]{GMM2}. These results
hold for both fields, and they leave open whether $\WOT$ is similar to $\SOTs$.

For real $\ell_3$ and real $\ell_{3/2}$ they proved that all topologies between $\WOT$ and $\SOTs$ are similar
\cite[Theorem~1.3]{GMM2}. They were ``inclined to believe'' the same of real $\ell_p$ for all $p\ne2$ \cite[p.~13]{GMM2}, and
wrote that for complex $\ell_p$ ``the situation might well be different'' \cite[p.~4]{GMM2}.

In this paper we give a positive answer to Question~1.1 of \cite{GMM2} for all $p\ne2$ and both fields.

\begin{theorem}\label{thm:main}
Let $1<p<\infty$, $p\ne2$, and let $X=\ell_p$ over $\mathbb R$ or $\mathbb C$. All topologies $\tau$ on $\B(X)$
with $\WOT\subset\tau\subset\SOTs$ are similar. In particular they have the same nowhere dense sets, the same
meager sets and the same comeager sets.
\end{theorem}

As in \cite{GMM2}, the proof of Theorem~\ref{thm:main} uses norming vectors. A vector $v\ne0$ is \emph{norming} for a
contraction $T$ if $\norm{Tv}=\norm v$ (for $\norm T=1$ this is the definition of \cite[p.~9]{GMM2}). If $T_\nu\to T$ for
$\WOT$ in $\B(\ell_p)$ and $v$ is norming for $T$, then $T_\nu v\to Tv$ in norm by uniform convexity.

Grivaux, Matheron and Menet showed for $p>2$ that if the contractions whose norming vectors span a dense subspace of $\ell_p$
are $\SOT$-dense in $\B(\ell_p)$, then all topologies between $\WOT$ and $\SOTs$ are similar
\cite[Theorem~1.2 and Corollary~2.15]{GMM2}. They proved this density for real $\ell_3$ \cite[Proposition~4.2]{GMM2}.

We prove for all $p>2$ and both fields that the contractions whose norming vectors span a dense subspace are $\SOTs$-dense,
hence $\SOT$-dense (Proposition~\ref{prop:dense}).

The step from this density to Theorem~\ref{thm:main} is Lemma~\ref{lem:continuity}, which we prove with the arguments of
\cite{GMM1,GMM2}: for $p>2$, if the finitely supported norming vectors of a contraction $T$ span a dense subspace and no row
of the matrix of $T$ is zero, then every sequence of contractions that converges to $T$ for $\WOT$ converges to $T$ for
$\SOTs$. The contractions that we construct have both properties. For $p<2$ we use duality.

Proposition~\ref{prop:dense} is a consequence of a theorem on finite matrices. For $n\ge1$ let $\ell_p^n$ be the space
$\K^n$ with the norm $\norm x_p=(\sum_i\abs{x_i}^p)^{1/p}$.

\begin{theorem}\label{thm:completion}
Let $p>2$, let $A$ be an $m\times n$ matrix over $\K$ whose norm as a map from $\ell_p^n$ to $\ell_p^m$ is less than
$1$, and let $\varepsilon>0$. There are $2n\times n$ matrices $B$ and $C$ over $\K$ such that $B$ has norm less than
$\varepsilon$ as a map from $\ell_p^n$ to $\ell_p^{2n}$, the matrix
\[
 S=\begin{pmatrix}A&0\\B&C\end{pmatrix}\colon\ \ell_p^{2n}\longrightarrow\ell_p^{m+2n}
\]
is a contraction whose norming vectors span $\K^{2n}$, and none of the last $2n$ rows of $S$ is zero.
\end{theorem}

In the proof of Proposition~\ref{prop:dense} the matrix $S$ is extended to a contraction $T$ of $\ell_p$. The zero block and
the small norm of $B$ make $T$ close, for $\SOTs$, to the operator given by the matrix $A$. We choose $A$ without zero rows,
and the last condition on $S$ then ensures that no row of $T$ is zero, as Lemma~\ref{lem:continuity} requires.

In the proof of Theorem~\ref{thm:completion}, $S$ is obtained from $A$ by adding $n$ columns and $n$ pairs of rows. The two
rows of a pair agree in the first $n$ columns. In the last $n$ columns each has a single nonzero entry, and the two entries
stand in the same column and differ only in sign.

Pairs of rows of this form were introduced by Grivaux, Matheron and Menet \cite[Definition~4.16]{GMM2}. They start from a
matrix of norm $1$, and in each step they add new pairs of rows and one new column that all the new pairs share. For real
scalars and $p=3$ they obtain after finitely many steps a matrix whose norming vectors span the whole domain.

We use one step, in which each pair of rows has its own new column. In the first $n$ columns both rows of the $j$th pair are
the $j$th row of $\delta L$, where $L$ is an $n\times n$ matrix and $\delta>0$ is small, which is possible because $p>2$.
For $L$ we take a matrix with the largest value of $\abs{\det L}$ among all matrices that satisfy
$\norm{Ax}_p^p+\norm{Lx}_p^p\le\norm x_p^p$ for every $x\in\K^n$.

By a theorem of Lewis \cite{Lewis} on matrices of largest determinant, which generalizes John's theorem on ellipsoids
\cite{John}, the vectors $x\ne0$ for which equality holds span $\K^n$ (Lemma~\ref{lem:contact}). There is a constant $t>0$
such that for every such $x$ and every choice of signs the vector $(x,z)$ with $z_j=\pm t(Lx)_j$ is norming for $S$. These
vectors $(x,z)$ span $\K^{2n}$. If $A$ is a multiple of a Hadamard matrix, then $S$ is explicit (Section~\ref{sec:remarks}).

By Theorem~\ref{thm:main}, a property typical for $\SOTs$ is typical for every $\tau$ with $\WOT\subset\tau\subset\SOTs$.

\begin{corollary}\label{cor:typical}
Let $1<p<\infty$, $p\ne2$, let $X=\ell_p$ over $\mathbb R$ or $\mathbb C$, and let $\tau$ be a topology on $\B(X)$ with
$\WOT\subset\tau\subset\SOTs$. For $\tau$, a typical contraction $T$ has the following properties.

\textup{(a)} $T$ and $T^*$ have no eigenvalue. Equivalently, $T-\lambda I$ and $T^*-\lambda I$ are injective with dense
range for every $\lambda\in\K$. If $\K=\mathbb R$, the complexifications of $T$ and $T^*$ have no eigenvalue.

\textup{(b)} $T$ is not surjective.

\textup{(c)} $T$ does not attain its norm, that is, $\norm{Tx}<\norm T$ for every $x\in X$ with $\norm x=1$.

\textup{(d)} If $\K=\mathbb C$ and $M>1$ is fixed, then $R=(MT)^*$ is hypercyclic, that is, some $y\in X^*$ has a dense
orbit $\{R^jy:j\ge0\}$.

\textup{(e)} $T$ is an extreme point of the convex set $\B(X)$.
\end{corollary}

For $\SOTs$, Grivaux, Matheron and Menet proved part (c) for both fields and parts (a), (b) and (d) for complex scalars
\cite{GMM1,GMM2}. By \cite[Theorem~1.2]{GMM2} these results hold also for $\SOT$ if $p>2$ and for $\SOTd$ if $p<2$. For
complex scalars and $\SOT$ they also proved that $T^*$ has no eigenvalue \cite[Proposition~3.9]{GMM1}. For complex scalars
and $\WOT$ they proved that $T$ has no eigenvalue if $p>2$ and that $T^*$ has no eigenvalue if $p<2$
\cite[Corollary~3.6]{GMM2}. We prove (a) and (b) for both fields.

For $p>2$, by a result of Kan \cite[Proposition~2.6]{Kan}, a contraction whose norming vectors span a dense subspace is an
extreme point of $\B(\ell_p)$. Hence the extreme points are dense by Proposition~\ref{prop:dense}. They also form a
countable intersection of $\WOT$-open sets, and this gives part (e). For $p<2$ we use duality.

Several questions of Grivaux and Matheron \cite{GM} and of Grivaux, Matheron and Menet \cite{GMM1,GMM2} concern $\SOT$ and
$1<p<2$. For complex $\ell_p$, Question~8.5 of \cite{GMM1} asks whether $(MT)^*$ is hypercyclic for a typical contraction
$T$ and fixed $M>1$, and whether $T$ has no eigenvalue. Both answers are positive, by (d) and (a).

Questions~6.9 and~7.18 of \cite{GMM2} ask, also for $\SOT$ and $1<p<2$, whether a typical contraction does not attain its
norm and whether it is surjective. By (c) and (b), it does not attain its norm and is not surjective. For real $\ell_{3/2}$
the first statement follows already from \cite[Theorem~1.3]{GMM2}, and the second is noted in \cite[p.~39]{GMM2}.

By Theorem~\ref{thm:main}, every $\SOTs$-comeager subset of $\B(\ell_p)$ is $\SOT$-comeager. For $p>2$ Grivaux, Matheron and
Menet proved this in \cite[Corollary~5.13]{GMM1} and \cite[Theorem~1.2]{GMM2}. For $p<2$ it answers Question~8.6 of
\cite{GMM1}.

Grivaux and Matheron proved two results on typical contractions of complex $\ell_p$ for $\SOTs$, one on the local spectra
\cite[Theorem~3.1]{GM} and one on the orbits \cite[Proposition~4.1]{GM}. For $p<2$ both therefore hold also for $\SOT$,
which answers Question~6.5 of \cite{GM}.

Gillet proved that on the set of positive contractions of complex $\ell_2$, those that map nonnegative sequences to
nonnegative sequences, all Polish topologies between $\WOT$ and $\SOTs$ are similar \cite[Theorem~1.5]{Gillet}. Whether the
four topologies are similar on the positive contractions of $\ell_p$ for $p\ne2$ is Open Problem~5.2 of \cite{Gillet}. The
contractions in the proof of Proposition~\ref{prop:dense} are not positive, because $S$ has negative entries.

\section{The topologies on the set of contractions}\label{sec:topologies}

Let $1<p<\infty$, $X=\ell_p$ and $q=p/(p-1)$. We denote by $(e_j)_{j\ge1}$ the canonical basis of $X$ and by
$(e_i^*)_{i\ge1}$ the coordinate functionals, the canonical basis of $X^*=\ell_q$. The adjoint is the Banach space adjoint,
so that $T\mapsto T^*$ is linear.

We regard an operator $T$ on $X$ as an infinite matrix. Its \emph{entry} in row $i$ and column $j$ is $e_i^*(Te_j)$, its
$j$th \emph{column} is the vector $Te_j$, and its $i$th \emph{row} is the functional $T^*e_i^*$.

For $N\ge1$ let $P_N$ be the projection $P_Nx=(x_1,\dots,x_N,0,0,\dots)$. For all $x\in X$ and $y\in X^*$ we have
$P_Nx\to x$ and $P_N^*y\to y$ in norm as $N\to\infty$.

\begin{lemma}[Entries, rows and columns]\label{lem:coordinates}
On $\B(X)$, $\WOT$ is the topology of convergence of every entry, and $\SOTs$ is the topology of norm convergence of
every column and of every row. Both topologies are metrizable. For $T\in\B(X)$ the sets
\begin{equation}\label{eq:nbhd}
 \{R\in\B(X):\ \norm{(R-T)e_j}<\varepsilon\ \text{and}\ \norm{(R-T)^*e_j^*}<\varepsilon\ \text{for}\ 1\le j\le N\},
\end{equation}
with $N\ge1$ and $\varepsilon>0$, form a basis of neighborhoods of $T$ for $\SOTs$.
\end{lemma}

These descriptions of $\WOT$ and $\SOTs$ on a bounded set of operators are standard.

\begin{proof}
Let $(T_\nu)$ be a net in $\B(X)$, let $T\in\B(X)$, and suppose that $T_\nu e_j\to Te_j$ in norm for every $j$. By linearity
$T_\nu x\to Tx$ for all finitely supported $x$. These vectors are dense in $X$, and for $x,x'\in X$ we have
\[
 \norm{(T_\nu-T)x}\le\norm{(T_\nu-T)x'}+2\norm{x-x'} ,
\]
so that $T_\nu x\to Tx$ for all $x\in X$. In the same way, convergence of the rows gives $T_\nu^*y\to T^*y$ for all
$y\in X^*$, and convergence of the entries gives $y(T_\nu x)\to y(Tx)$ for all $x\in X$ and $y\in X^*$.

Each of the two topologies is therefore given by countably many pseudometrics, namely the absolute values of the differences
of the entries for $\WOT$, and the norms of the differences of the columns and of the rows for $\SOTs$. In both cases they
separate the points of $\B(X)$. Hence both are metrizable, and the sets \eqref{eq:nbhd} form a basis of neighborhoods of
$T$.
\end{proof}

\begin{lemma}[Similar topologies]\label{lem:similar}
Let $\sigma\subset\sigma'$ be topologies on a set such that every nonempty $\sigma'$-open set contains a nonempty
$\sigma$-open set. Then all topologies $\tau$ with $\sigma\subset\tau\subset\sigma'$ have the same dense, nowhere dense,
meager and comeager sets.
\end{lemma}

The hypothesis means that $\sigma$ and $\sigma'$ have the same sets with empty interior, and this is equivalent to
similarity \cite[p.~3]{GMM2}. Grivaux, Matheron and Menet observe that all topologies between two similar topologies are
similar to them \cite[p.~13]{GMM2}. It is well known that similar topologies have the same comeager sets; see
\cite[Lemma~2.1]{GMM2} and the references there.

\begin{proof}
Let $\tau_1$ and $\tau_2$ be two such topologies. A nonempty $\tau_1$-open set is $\sigma'$-open and contains a nonempty
$\sigma$-open set, which is $\tau_2$-open. Hence every nonempty $\tau_1$-open set contains a nonempty $\tau_2$-open set, and
the same holds with $\tau_1$ and $\tau_2$ exchanged. It follows that $\tau_1$ and $\tau_2$ have the same dense sets.

A set $D$ is nowhere dense if every nonempty open set contains a nonempty open set disjoint from $D$. Let $D$ be nowhere
dense for $\tau_2$, and let $U$ be a nonempty $\tau_1$-open set. Then $U$ contains a nonempty $\tau_2$-open set, which
contains a nonempty $\tau_2$-open set $U'$ disjoint from $D$, and $U'$ contains a nonempty $\tau_1$-open set. Hence $D$ is
nowhere dense for $\tau_1$. By symmetry $\tau_1$ and $\tau_2$ have the same nowhere dense sets, and therefore the same
meager sets and the same comeager sets.
\end{proof}

\begin{lemma}[Duality]\label{lem:duality}
The map $T\mapsto T^*$ is a bijection from $\B(\ell_p)$ onto $\B(\ell_q)$. It is a homeomorphism if both sets carry $\WOT$,
and also if both sets carry $\SOTs$.
\end{lemma}

In this way Grivaux, Matheron and Menet reduce $p<2$ to $p>2$ \cite[Section~3]{GMM2}.

\begin{proof}
The space $\ell_p$ is reflexive, so that $T^{**}=T$, and $\norm{T^*}=\norm T$. Hence the map is a bijection. The entry of
$T^*$ in row $j$ and column $i$ is the entry of $T$ in row $i$ and column $j$, and passing from $T$ to $T^*$ exchanges rows
and columns. By Lemma~\ref{lem:coordinates} the map $T\mapsto T^*$ is a homeomorphism in both cases.
\end{proof}

\section{Contact vectors of a matrix of largest determinant}\label{sec:contact}

Let $n\ge1$, let $1<p<\infty$, and let $F\colon\K^n\to[0,\infty)$ be a continuous function with $F(x)>0$ for $x\ne0$ and
$F(cx)=\abs c^pF(x)$ for all $c\in\K$. In Section~\ref{sec:completion} we take $F(x)=\norm x_p^p-\norm{Ax}_p^p$ for a matrix
$A$ of norm less than $1$.

Let $Q=\{x\in\K^n:F(x)=1\}$. The function $F$ has a positive minimum on the unit sphere of $\ell_p^n$, and hence $Q$ is
bounded. It is also closed, and every nonzero vector is a multiple of a vector in $Q$. Therefore
\[
 \alpha(M)=\max_{x\in Q}\norm{Mx}_p
\]
is a norm on the space of the $n\times n$ matrices $M$ over $\K$. We call an $n\times n$ matrix $L$ \emph{admissible} for
$F$ if $\alpha(L)\le1$, that is, if
\begin{equation}\label{eq:feasible}
 \norm{Lx}_p^p\le F(x)\qquad\text{for all }x\in\K^n .
\end{equation}
A \emph{contact vector} of an admissible matrix $L$ is a vector $x\ne0$ with $\norm{Lx}_p^p=F(x)$.

\begin{lemma}[Contact vectors]\label{lem:contact}
Among the matrices $L$ that are admissible for $F$ there is one for which $\abs{\det L}$ is largest. Every such $L$ is
invertible, and there are contact vectors $x_1,\dots,x_l$ of $L$, linear functionals $y_1,\dots,y_l$ of norm $1$ on
$\ell_p^n$ and positive numbers $c_1,\dots,c_l$ such that $y_i(Lx_i)=\norm{Lx_i}_p=1$ for every $i$, and
\begin{equation}\label{eq:inverse}
 L^{-1}v=\sum_{i=1}^lc_i\,y_i(v)\,x_i\qquad\text{for all }v\in\K^n .
\end{equation}
In particular the contact vectors of $L$ span $\K^n$.
\end{lemma}

The lemma follows from a theorem of Lewis \cite{Lewis} on matrices of largest determinant in the unit ball of a norm. The
proof below is the same for both fields.

If $L$ is applied to \eqref{eq:inverse}, the formula becomes a decomposition of the identity, as in John's theorem on
ellipsoids \cite{John}. For real scalars the lemma also follows from theorems of Bastero and Romance \cite[Theorem~3]{BR}
and of Gordon, Litvak, Meyer and Pajor \cite[Theorem~3.1]{GLMP}, which extend John's theorem to sets that need not be convex
or symmetric. These two theorems concern the affine images of largest volume of one set inside a second set. Here the sets
are $\{x:F(x)\le1\}$ and the unit ball of $\ell_p^n$. Both are symmetric, and for symmetric sets it suffices to consider
linear images; compare \cite[Remark~3.12]{GLMP}.

\begin{proof}
\emph{Step 1: the largest determinant.} The set of admissible matrices is the unit ball of the norm $\alpha$, hence compact,
and $\abs{\det L}$ has a largest value on it. This value is positive, because small multiples of $I$ are admissible. Let $L$
be an admissible matrix for which it is attained. Then $L$ is invertible.

\emph{Step 2: an inequality for the trace.} We claim that
\begin{equation}\label{eq:trace}
 \re\tr(L^{-1}M)\le n\,\alpha(M)\qquad\text{for every }n\times n\text{ matrix }M .
\end{equation}
For $t>0$ the matrix $(1+t\alpha(M))^{-1}(L+tM)$ is admissible, because $\alpha(L+tM)\le1+t\alpha(M)$. Its determinant is at
most $\abs{\det L}$ in absolute value, and after division by $\abs{\det L}$ we obtain
\[
 1+t\re\tr(L^{-1}M)+O(t^2)=\abs{\det(I+tL^{-1}M)}\le(1+t\alpha(M))^n=1+nt\,\alpha(M)+O(t^2)
\]
as $t\to0$. Comparing the terms of order $t$ gives \eqref{eq:trace}. This is Lewis's theorem for $\alpha$.

\emph{Step 3: the formula for $L^{-1}$.} For $x\in Q$ and a linear functional $y$ of norm $1$ on $\ell_p^n$ let $Z_{x,y}$ be
the matrix of the map $v\mapsto y(v)\,x$. These matrices form a compact set. Its convex hull $\mathcal C$ in the real vector
space of the $n\times n$ matrices over $\K$ is therefore compact. We show that $\frac1nL^{-1}\in\mathcal C$. Every real
linear functional on this space has the form $Z\mapsto\re\tr(MZ)$ with a matrix $M$, and $\tr(MZ_{x,y})=y(Mx)$. If
$\frac1nL^{-1}$ were not in $\mathcal C$, then by separation there would be a matrix $M$ with
\[
 \tfrac1n\re\tr(ML^{-1})>\max_{x\in Q,\,\norm y=1}\re y(Mx)=\max_{x\in Q}\norm{Mx}_p=\alpha(M),
\]
which contradicts \eqref{eq:trace}.

Hence \eqref{eq:inverse} holds with vectors $x_i\in Q$, functionals $y_i$ of norm $1$ and numbers $c_i>0$ whose sum
is $n$. By \eqref{eq:inverse}, $I=\sum_ic_i\,LZ_{x_i,y_i}$, and the trace of this identity is $n=\sum_ic_i\,y_i(Lx_i)$. Since
$\abs{y_i(Lx_i)}\le\norm{Lx_i}_p\le1$, it follows that $y_i(Lx_i)=\norm{Lx_i}_p=1$ for every $i$. The $x_i$ are therefore
contact vectors. By \eqref{eq:inverse} the range $\K^n$ of $L^{-1}$ is contained in the span of $x_1,\dots,x_l$.
\end{proof}

\section{Pairs of rows and the proof of Theorem~\ref{thm:completion}}\label{sec:completion}

In the proof of Theorem~\ref{thm:completion} the matrix $S$ has the form
\begin{equation}\label{eq:form}
 S=\begin{pmatrix}A&0\\ \delta L&\eta I\\ \delta L&-\eta I\end{pmatrix}
\end{equation}
with an $n\times n$ matrix $L$ and numbers $\delta,\eta>0$. For $1\le j\le n$ the rows $m+j$ and $m+n+j$ of $S$ form a pair:
they agree in the first $n$ columns, and in the last $n$ columns their only nonzero entries are $\eta$ and $-\eta$ in
column $n+j$.

Pairs of rows of this form were introduced by Grivaux, Matheron and Menet \cite[Definition~4.16]{GMM2}, with one new column
for all pairs. They showed that $\delta$ is small if the norm of the new column is close to $1$ \cite[Lemma~4.29]{GMM2}. The
next lemma gives explicit values of $\eta$ and $\delta$.

\begin{lemma}[One pair of rows]\label{lem:scalar}
Let $p>2$ and $r>1$, and put
\begin{equation}\label{eq:thetak}
 \theta=\frac{r^{p-1}}{(r+1)^{p-1}+(r-1)^{p-1}},\qquad
 \kappa=\theta\,\bigl((r+1)^{p-1}-(r-1)^{p-1}\bigr).
\end{equation}
Then $0<\theta<\frac12$, and for all $u,z\in\K$
\begin{equation}\label{eq:scalar}
 \theta\,\bigl(\abs{z+u}^p+\abs{z-u}^p\bigr)\le\abs z^p+\kappa\,\abs u^p,
\end{equation}
with equality if $z=ru$ or $z=-ru$. As $r\to\infty$, the quotient $\kappa/r^{p-2}$ tends to $p-1$, and in particular
$\kappa\to\infty$.
\end{lemma}

These values are $\eta=\theta^{1/p}$ and $\delta=\eta\,\kappa^{-1/p}$. For a single pair the lemma states that the
$2\times2$ matrix with the rows $(\delta,\eta)$ and $(\delta,-\eta)$ is a contraction of $\ell_p^2$ and that the vectors
$(\kappa^{1/p},r)$ and $(\kappa^{1/p},-r)$ are norming for it. Since $\kappa\to\infty$ as $r\to\infty$, $\delta$ is as small
as we like. Contractions of $\ell_p^2$ with two norming directions were studied by Kan \cite[Section~5]{Kan}.

In the proof of Theorem~\ref{thm:completion} the matrix \eqref{eq:form} is applied to a vector $(x,z)$ with $x,z\in\K^n$,
and \eqref{eq:scalar} is used for the $j$th pair of rows with $z_j$ and $\kappa^{-1/p}(Lx)_j$ in place of $z$ and $u$.

\begin{proof}
\emph{Step 1: $\theta<\frac12$.} For $t>0$ put
\[
 \mu(t)=(1+t)^{p-1}+\sgn(1-t)\,\abs{1-t}^{p-1}.
\]
The function $\mu$ is continuous, and it tends to $2$ as $t\to0$. For $t\ne1$ its derivative is
$(p-1)\bigl((1+t)^{p-2}-\abs{1-t}^{p-2}\bigr)$, and it is positive because $p>2$. Hence $\mu$ is strictly increasing, and
$\mu(t)>2$ for $t>0$. By \eqref{eq:thetak}, $\mu(1/r)=1/\theta$, and therefore $\theta<\frac12$.

\emph{Step 2: the inequality for $z\ge0$ and $u=1$.} For $\rho\ge0$ let
\[
 g(\rho)=\theta\,\bigl((\rho+1)^p+\abs{\rho-1}^p\bigr)-\rho^p .
\]
For $\rho>0$ the derivative of $g$ is
\[
 g'(\rho)=p\,\rho^{p-1}\bigl(\theta\,\mu(1/\rho)-1\bigr).
\]
Since $\theta\,\mu(1/r)=1$ and $\mu$ is strictly increasing, $g'(\rho)$ is positive for $0<\rho<r$ and negative for
$\rho>r$. Hence $g(\rho)\le g(r)$ for all $\rho\ge0$. By \eqref{eq:thetak},
$r^p=r\,\theta\,\bigl((r+1)^{p-1}+(r-1)^{p-1}\bigr)$, and
\[
 g(r)=\theta\,(r+1)^{p-1}\bigl((r+1)-r\bigr)+\theta\,(r-1)^{p-1}\bigl((r-1)-r\bigr)=\kappa .
\]

\emph{Step 3: the inequality for all $z$ and $u$.} If $u=0$, then \eqref{eq:scalar} holds because $2\theta<1$. If $u\ne0$,
dividing \eqref{eq:scalar} by $\abs u^p$ replaces $(z,u)$ by $(z/u,1)$, and we may assume $u=1$.

Put $\rho=\abs z$ and $\xi=\re z$. Then $-\rho\le\xi\le\rho$ and $\abs{z\pm1}^2=\rho^2+1\pm2\xi$. The function
\[
 \xi\longmapsto(\rho^2+1+2\xi)^{p/2}+(\rho^2+1-2\xi)^{p/2}
\]
is even, and it is convex because $p/2\ge1$. Its largest value on $[-\rho,\rho]$ is its value $(\rho+1)^p+\abs{\rho-1}^p$ at
$\xi=\rho$. With Step~2 we obtain
\[
 \theta\,\bigl(\abs{z+1}^p+\abs{z-1}^p\bigr)-\abs z^p\le g(\rho)\le\kappa .
\]
For $z=\pm r$ both inequalities are equalities.

\emph{Step 4: the limit of $\kappa/r^{p-2}$.} By Step~1, $\theta=1/\mu(1/r)$ tends to $\frac12$ as $r\to\infty$. By the mean
value theorem $(r+1)^{p-1}-(r-1)^{p-1}=2(p-1)\zeta^{p-2}$ with $r-1<\zeta<r+1$. Hence $\kappa/r^{p-2}\to p-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:completion}]
\emph{Step 1: the matrix $L$.} The function $F(x)=\norm x_p^p-\norm{Ax}_p^p$ is continuous, it satisfies $F(cx)=\abs
c^pF(x)$, and $F(x)>0$ for $x\ne0$ because $A$ has norm less than $1$. By Lemma~\ref{lem:contact} there is a matrix $L$ with
the largest value of $\abs{\det L}$ among the matrices that are admissible for this $F$. The matrix $L$ satisfies
\begin{equation}\label{eq:slack}
 \norm{Ax}_p^p+\norm{Lx}_p^p\le\norm x_p^p\qquad\text{for all }x\in\K^n,
\end{equation}
with equality for the contact vectors of $L$. In particular $\norm{Lx}_p\le\norm x_p$.

\emph{Step 2: the matrix $S$, with $\norm B<\varepsilon$.} Let $r>1$, let $\theta$ and $\kappa$ be as in \eqref{eq:thetak},
and put
\[
 \eta=\theta^{1/p},\qquad\delta=\eta\,\kappa^{-1/p},\qquad
 B=\begin{pmatrix}\delta L\\ \delta L\end{pmatrix},\qquad C=\begin{pmatrix}\eta I\\-\eta I\end{pmatrix}.
\]
Since $2\theta<1$ and $\norm{Lx}_p\le\norm x_p$,
\[
 \norm{Bx}_p^p=2\delta^p\,\norm{Lx}_p^p=\frac{2\theta}\kappa\,\norm{Lx}_p^p\le\frac1\kappa\,\norm x_p^p .
\]
Hence $B$ has norm at most $\kappa^{-1/p}$. By Lemma~\ref{lem:scalar}, $\kappa^{-1/p}<\varepsilon$ if $r$ is large enough, and
we fix such an $r$. Every row of $C$ has an entry $\eta$ or $-\eta$, so that none of the last $2n$ rows of $S$ is zero.

\emph{Step 3: $S$ is a contraction.} Let $x,z\in\K^n$ and put $u=\kappa^{-1/p}Lx$. Then $\delta Lx=\eta u$, so that the image of
$(x,z)$ under $S$ consists of $Ax$, $\eta(u+z)$ and $\eta(u-z)$. We obtain
\begin{equation}\label{eq:chain}
\begin{aligned}
 \norm{S(x,z)}_p^p&=\norm{Ax}_p^p+\sum_{j=1}^n\theta\,\bigl(\abs{z_j+u_j}^p+\abs{z_j-u_j}^p\bigr)\\
 &\by{\eqref{eq:scalar}}{\le}\norm{Ax}_p^p+\sum_{j=1}^n\bigl(\abs{z_j}^p+\kappa\,\abs{u_j}^p\bigr)\\
 &=\norm{Ax}_p^p+\norm{Lx}_p^p+\norm z_p^p\by{\eqref{eq:slack}}{\le}\norm x_p^p+\norm z_p^p .
\end{aligned}
\end{equation}

\emph{Step 4: the norming vectors of $S$ span $\K^{2n}$.} Let $x$ be a contact vector of $L$, let $u=\kappa^{-1/p}Lx$, and let
$z_j=s_jru_j$ with signs $s_1,\dots,s_n\in\{1,-1\}$. By Lemma~\ref{lem:scalar} and Step~1 both inequalities in
\eqref{eq:chain} are equalities, so that $(x,z)$ is a norming vector of $S$.

The average of these vectors over all choices of signs is $(x,0)$. Two of these vectors whose signs differ only for the
index $j$ have the difference $\pm2ru_j\,(0,e_j)$. Hence the span of the norming vectors of $S$ contains $(x,0)$ for every
contact vector $x$, and it contains $(0,e_j)$ for every $j$ for which $L$ has a contact vector $x$ with $(Lx)_j\ne0$. The
same change of sign in a new column is used in \cite[Claim~4.27 and Remark~4.28]{GMM2}.

By Lemma~\ref{lem:contact} the contact vectors span $\K^n$ and $L$ is invertible. The vectors $Lx$, where $x$ runs through the
contact vectors, therefore also span $\K^n$, and for every $j$ one of them has a nonzero $j$th coordinate. Hence the norming
vectors of $S$ span $\K^{2n}$.
\end{proof}

The proof uses the hypothesis $p>2$ through Lemma~\ref{lem:scalar}, and for $p=2$ the theorem is false. Let $S$ be a
contraction between Hilbert spaces. The vectors $v$ with $\norm{Sv}=\norm v$ form a linear subspace, so that $S$ is an
isometry if they span its domain (compare \cite[Corollary~2.16]{GMM2}). A matrix $S$ as in Theorem~\ref{thm:completion}
would then satisfy $\norm{Bx}_2^2=\norm x_2^2-\norm{Ax}_2^2$ for all $x\in\K^n$, and the norm of $B$ would be at least
$(1-\norm A^2)^{1/2}$ for every $\varepsilon$.

\section{Points of continuity, their density, and the proof of Theorem~\ref{thm:main}}\label{sec:continuity}

\begin{lemma}[A two-point inequality]\label{lem:twopoint}
Let $p>2$. For all $a,b\in\K$,
\[
 \tfrac12\bigl(\abs{a+b}^p+\abs{a-b}^p\bigr)\ge\abs a^p+\tfrac p2\,\abs a^{p-2}\abs b^2 .
\]
\end{lemma}

Kan proved this inequality in a similar way \cite[Lemma~2.1]{Kan}, and it is (1) in \cite[Section~3]{GMM2}.

\begin{proof}
The function $\phi(t)=t^{p/2}$ is convex on $[0,\infty)$, and the mean of $\abs{a+b}^2$ and $\abs{a-b}^2$ is
$\abs a^2+\abs b^2$. The left side of the lemma is therefore at least $\phi(\abs a^2+\abs b^2)$. By convexity again,
$\phi(t_0+t)\ge\phi(t_0)+\phi'(t_0)t$ for all $t_0,t\ge0$. For $t_0=\abs a^2$ and $t=\abs b^2$ the right side of this
inequality is $\abs a^p+\frac p2\abs a^{p-2}\abs b^2$.
\end{proof}

\begin{lemma}[Points of continuity]\label{lem:continuity}
Let $p>2$, and let $T\in\B(\ell_p)$ be such that the finitely supported norming vectors of $T$ span a dense subspace
of $\ell_p$ and no row of $T$ is zero. If a sequence $(T_\nu)$ in $\B(\ell_p)$ converges to $T$ for $\WOT$, then it
converges to $T$ for $\SOTs$.
\end{lemma}

In the terms of \cite{GMM2}, $T$ is a point of continuity of the identity map from $(\B(\ell_p),\WOT)$ to
$(\B(\ell_p),\SOTs)$. Grivaux, Matheron and Menet proved the convergence for $\SOT$ \cite[Proposition~2.14]{GMM2}. For the
adjoints we use the argument of \cite[Lemma~3.3]{GMM2} and \cite[Proposition~5.16]{GMM1}, where $T$ is a finite matrix with
one norming vector $v$ such that every coordinate of $Tv$ is nonzero. Here a norming vector is chosen for each row
separately. Gillet used families of norming vectors in a similar way for positive contractions of complex $\ell_2$
\cite[Theorem~1.8]{Gillet}.

\begin{proof}
\emph{Step 1: $T_\nu\to T$ for $\SOT$.} Let $v$ be a norming vector of $T$ with $\norm v=1$. Then $T_\nu v\to Tv$ weakly, and
\[
 1=\norm{Tv}\le\liminf_\nu\norm{T_\nu v}\le\limsup_\nu\norm{T_\nu v}\le1 .
\]
Since $\ell_p$ is uniformly convex, weak convergence together with convergence of the norms implies norm convergence, and
hence $T_\nu v\to Tv$ in norm. The norming vectors of $T$ span a dense subspace and all operators are contractions, and
therefore $T_\nu\to T$ for $\SOT$.

\emph{Step 2: unit vectors $w_\nu$ with $\abs{e_i^*(T_\nu w_\nu)}\ge\beta$.} Suppose that $T_\nu$ does not converge to $T$ for
$\SOTs$. By Step~1 and Lemma~\ref{lem:coordinates} there are an index $i$ and a number $\beta>0$ such that, after passing to
a subsequence, $\norm{T_\nu^*e_i^*-T^*e_i^*}\ge4\beta$ for all $\nu$.

By hypothesis the $i$th row $T^*e_i^*$ of $T$ is not zero, and the finitely supported norming vectors of $T$ span a dense
subspace. Hence one of these vectors, $v$, satisfies $e_i^*(Tv)\ne0$. We may take $\norm v=1$. Choose $N$ such
that $v=P_Nv$ and $\norm{(I-P_N)^*T^*e_i^*}\le\beta$. The first $N$ entries of the $i$th row of $T_\nu$ converge to those of
$T$, so that $\norm{P_N^*(T_\nu-T)^*e_i^*}\le\beta$ for all large $\nu$, and then
\[
 \norm{(I-P_N)^*T_\nu^*e_i^*}\ge\norm{(T_\nu-T)^*e_i^*}-\norm{P_N^*(T_\nu-T)^*e_i^*}-\norm{(I-P_N)^*T^*e_i^*}\ge2\beta .
\]
The functional $x\mapsto e_i^*(T_\nu(I-P_N)x)$ therefore has norm at least $2\beta$, and there is a unit vector $x$ at which
its absolute value is at least $\beta$. We divide $(I-P_N)x$ by its norm, which is at most $1$, and obtain a vector $w_\nu$
with
\[
 \norm{w_\nu}=1,\qquad P_Nw_\nu=0,\qquad\abs{e_i^*(T_\nu w_\nu)}\ge\beta .
\]

\emph{Step 3: the two-point inequality for $v\pm tw_\nu$.} Let $t>0$. The supports of $v$ and $w_\nu$ are disjoint, and hence
$\norm{v\pm tw_\nu}^p=1+t^p$. For every coordinate $j$ we apply Lemma~\ref{lem:twopoint} to $a=e_j^*(T_\nu v)$ and
$b=t\,e_j^*(T_\nu w_\nu)$. We keep the term with $\abs b^2$ for $j=i$, drop it for $j\ne i$, and sum over $j$. Since $T_\nu$
is a contraction, we obtain
\[
 1+t^p\ge\tfrac12\bigl(\norm{T_\nu(v+tw_\nu)}^p+\norm{T_\nu(v-tw_\nu)}^p\bigr)
 \ge\norm{T_\nu v}^p+\tfrac p2\,\abs{e_i^*(T_\nu v)}^{p-2}\beta^2t^2 .
\]

Now let $\nu\to\infty$. By Step~1, $\norm{T_\nu v}\to1$ and $e_i^*(T_\nu v)\to e_i^*(Tv)$, and it follows that
\[
 t^p\ge\tfrac p2\,\abs{e_i^*(Tv)}^{p-2}\beta^2t^2\qquad\text{for every }t>0 .
\]
Since $p>2$ and $e_i^*(Tv)\ne0$, this inequality fails for small $t$. The contradiction shows that $T_\nu\to T$ for $\SOTs$.
\end{proof}

\begin{proposition}[Density of the points of continuity]\label{prop:dense}
Let $p>2$. Every nonempty $\SOTs$-open subset of $\B(\ell_p)$ contains a contraction $T$ such that the finitely supported
norming vectors of $T$ span a dense subspace of $\ell_p$ and no row of $T$ is zero.
\end{proposition}

For real $\ell_3$, Grivaux, Matheron and Menet proved that the contractions whose norming vectors span a dense subspace are
$\SOT$-dense \cite[Proposition~4.2]{GMM2}.

\begin{proof}
Let $T_0\in\B(\ell_p)$, $N\ge1$ and $\varepsilon>0$. By Lemma~\ref{lem:coordinates} it suffices to find a contraction $T$ as
in the statement with $\norm{(T-T_0)e_j}<\varepsilon$ and $\norm{(T-T_0)^*e_j^*}<\varepsilon$ for $1\le j\le N$.

\emph{Step 1: a matrix $A$ of norm less than $1$ near $T_0$.} As $n\to\infty$, $P_nT_0P_n\to T_0$ for $\SOTs$, because
$P_nx\to x$ and $P_n^*y\to y$ in norm and all operators are contractions. Fix $n\ge N$ such that
$\norm{(P_nT_0P_n-T_0)e_j}<\varepsilon/3$ and $\norm{(P_nT_0P_n-T_0)^*e_j^*}<\varepsilon/3$ for $1\le j\le N$.

We regard $P_nT_0P_n$ as an $n\times n$ matrix. Its norm as a map from $\ell_p^n$ to $\ell_p^n$ is at most $1$. We multiply
the matrix by a number less than $1$ and close to $1$, and then change the rows that are zero by a small amount. In this way
we obtain an $n\times n$ matrix $A$ without zero rows such that $\norm A<1$ and $\norm{A-P_nT_0P_n}<\varepsilon/3$.

\emph{Step 2: the contraction $T$.} Let $S$ be the $3n\times2n$ matrix that Theorem~\ref{thm:completion} gives for $A$ and
$\varepsilon/3$. Let $T$ be the operator on $\ell_p$ that acts as $S$ from the first $2n$ coordinates to the first $3n$
coordinates and satisfies $Te_{2n+j}=e_{3n+j}$ for $j\ge1$, as in \cite[Section~4.7]{GMM2}. The operator $T$ is a
contraction, because for $x\in\ell_p$
\[
 \norm{Tx}^p=\norm{S(x_1,\dots,x_{2n})}_p^p+\sum_{j>2n}\abs{x_j}^p\le\norm x^p .
\]

\emph{Step 3: $T$ is close to $T_0$.} Let $1\le j\le N$. The first $n$ entries of the column $Te_j$ are those of $Ae_j$, the
next $2n$ entries are those of $Be_j$, and the other entries are zero. Hence
\[
 \norm{(T-T_0)e_j}\le\norm{Be_j}+\norm{(A-P_nT_0P_n)e_j}+\norm{(P_nT_0P_n-T_0)e_j}<\varepsilon .
\]
The $j$th row of $T$ is the $j$th row of $A$ followed by zeros, and hence
\[
 \norm{(T-T_0)^*e_j^*}\le\norm{(A-P_nT_0P_n)^*e_j^*}+\norm{(P_nT_0P_n-T_0)^*e_j^*}<\varepsilon .
\]

\emph{Step 4: the norming vectors and the rows of $T$.} The norming vectors of $S$ span $\K^{2n}$, and they are norming for
$T$ when they are extended by zeros. The vectors $e_{2n+j}$ with $j\ge1$ are norming for $T$. The finitely supported norming
vectors of $T$ therefore span all finitely supported vectors.

The first $n$ rows of $T$ are not zero because $A$ has no zero row, and the next $2n$ rows are not zero by
Theorem~\ref{thm:completion}. For $j\ge1$ row $3n+j$ has the entry $1$ in column $2n+j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let $p>2$. By Lemma~\ref{lem:similar} it suffices to show that every nonempty $\SOTs$-open subset $U$ of $\B(\ell_p)$
contains a nonempty $\WOT$-open set. By Proposition~\ref{prop:dense} there is a $T\in U$ that satisfies the hypotheses of
Lemma~\ref{lem:continuity}.

We claim that $U$ is a neighborhood of $T$ for $\WOT$. Otherwise, since $\WOT$ is metrizable on $\B(\ell_p)$, there are
contractions $T_\nu\notin U$ with $T_\nu\to T$ for $\WOT$. By Lemma~\ref{lem:continuity}, $T_\nu\to T$ for $\SOTs$, and this
is impossible because $U$ is $\SOTs$-open. Hence $U$ contains a $\WOT$-open set that contains $T$. The argument is that of
\cite[Lemma~2.3 and Remark~2.4]{GMM2}.

Now let $1<p<2$. Then $q>2$, and by the first part every nonempty $\SOTs$-open subset of $\B(\ell_q)$ contains a nonempty
$\WOT$-open set. By Lemma~\ref{lem:duality} the same holds in $\B(\ell_p)$, and Lemma~\ref{lem:similar} applies.
\end{proof}

\section{Typical contractions and the proof of Corollary~\ref{cor:typical}}\label{sec:typical}

For $\SOTs$, Grivaux, Matheron and Menet proved parts (a), (b) and (d) of Corollary~\ref{cor:typical} for complex scalars
and part (c) for both fields. We prove (a) and (b) for $\SOTs$ and both fields, and (e) for $\WOT$. By
Theorem~\ref{thm:main} this gives the corollary for every $\tau$.

\begin{lemma}[Complexification]\label{lem:complexification}
Let $1\le p<\infty$, and let $T$ be a bounded operator on real $\ell_p$. The complexification $T_{\mathbb C}$ of $T$, given
on complex $\ell_p$ by $T_{\mathbb C}(u+iw)=Tu+iTw$ for real sequences $u$ and $w$, has the norm $\norm{T_{\mathbb C}}=\norm
T$.
\end{lemma}

The lemma is well known.

\begin{proof}
There is a constant $c_p>0$ such that
\[
 \frac1{2\pi}\int_0^{2\pi}\abs{\re(e^{i\varphi}\zeta)}^p\,d\varphi=c_p\abs\zeta^p\qquad\text{for all }\zeta\in\mathbb C .
\]
Let $x$ be a vector of complex $\ell_p$. Since $\re(e^{i\varphi}T_{\mathbb C}x)=T\re(e^{i\varphi}x)$, summation over the
coordinates gives
\[
 c_p\norm{T_{\mathbb C}x}^p=\frac1{2\pi}\int_0^{2\pi}\norm{T\re(e^{i\varphi}x)}^p\,d\varphi
 \le\norm T^p\,\frac1{2\pi}\int_0^{2\pi}\norm{\re(e^{i\varphi}x)}^p\,d\varphi=c_p\norm T^p\norm x^p ,
\]
and hence $\norm{T_{\mathbb C}}\le\norm T$. The operator $T$ is the restriction of $T_{\mathbb C}$ to the real sequences, and
therefore $\norm T\le\norm{T_{\mathbb C}}$.
\end{proof}

\begin{proposition}[No eigenvalues]\label{prop:eigen}
Let $1<p<\infty$. The set of the contractions $T$ of $\ell_p$ such that $T$ and $T^*$ have no eigenvalue is comeager in
$\B(\ell_p)$ for $\SOTs$. If $\K=\mathbb R$, the set of the contractions $T$ such that $T_{\mathbb C}$ and
$(T^*)_{\mathbb C}$ have no eigenvalue is also comeager for $\SOTs$.
\end{proposition}

For complex scalars, Eisner and M\'atrai proved the proposition for $p=2$ \cite[Proposition~6.11]{EM}, and Grivaux, Matheron
and Menet proved it for all $p$ \cite[Propositions~7.1 and~7.2]{GMM1}; see also \cite[Corollary~3.2]{GM}. For complex
scalars and $\SOT$, Grivaux, Matheron and Menet also proved that the adjoint of a typical contraction has no eigenvalue
\cite[Proposition~3.9]{GMM1} and that, if $p>2$, a typical contraction has no eigenvalue \cite[Theorem~5.3]{GMM1}. For
complex scalars and $\WOT$ they proved that a typical contraction has no eigenvalue if $p>2$ and that its adjoint has no
eigenvalue if $p<2$ \cite[Corollary~3.6]{GMM2}.

\begin{proof}
An eigenvalue of a real operator is an eigenvalue of its complexification. We therefore consider complex eigenvalues and
complex eigenvectors for both fields, and write $T_{\mathbb C}=T$ if $\K=\mathbb C$. For $i,k\ge1$ let $E_{i,k}$ be the set of
all $T\in\B(\ell_p)$ for which there are $\lambda\in\mathbb C$ and a vector $x$ of complex $\ell_p$ with
\[
 T_{\mathbb C}x=\lambda x,\qquad\norm x\le1,\qquad\abs{x_i}\ge\frac1k .
\]
If $T_{\mathbb C}$ has an eigenvalue, then $T$ lies in one of these countably many sets.

\emph{Step 1: $E_{i,k}$ is closed for $\SOTs$.} By Lemma~\ref{lem:coordinates} it suffices to consider sequences. Let
$(T_\nu)$ be a sequence in $E_{i,k}$ that converges to $T$ for $\SOTs$. Let $\lambda_\nu$ and $x^{(\nu)}$ be a number and a
vector as in the definition of $E_{i,k}$ for $T_\nu$. By Lemma~\ref{lem:complexification}, $\abs{\lambda_\nu}\le1$. The unit
ball is weakly compact, and as in \cite[Fact~3.9]{GM} we pass to a subsequence with $\lambda_\nu\to\lambda$ and
$x^{(\nu)}\to x$ weakly. The limits satisfy $\norm x\le1$ and $\abs{x_i}\ge1/k$.

For $y$ in complex $\ell_q$ we have $(T_\nu^*)_{\mathbb C}\,y\to(T^*)_{\mathbb C}\,y$ in norm, and therefore
\[
 y\bigl((T_\nu)_{\mathbb C}x^{(\nu)}\bigr)=\bigl((T_\nu^*)_{\mathbb C}\,y\bigr)(x^{(\nu)})\longrightarrow
 \bigl((T^*)_{\mathbb C}\,y\bigr)(x)=y(T_{\mathbb C}x).
\]
The left side is $\lambda_\nu\,y(x^{(\nu)})$ and converges to $\lambda\,y(x)$. Hence $T_{\mathbb C}x=\lambda x$, and
$T\in E_{i,k}$.

\emph{Step 2: $E_{i,k}$ has empty interior for $\SOTs$.} Let $T_0\in\B(\ell_p)$, $N\ge1$ and $\varepsilon>0$. Step~1 of the
proof of Proposition~\ref{prop:dense} works for every $p$ with $1<p<\infty$. With $\varepsilon/4$ in place of
$\varepsilon/3$ it gives $n\ge N$ and an $n\times n$ matrix $A$ with $\norm A<1$ such that, after extension of $A$ by zeros
to an operator on $\ell_p$, $\norm{(A-T_0)e_j}<\varepsilon/2$ and $\norm{(A-T_0)^*e_j^*}<\varepsilon/2$ for $1\le j\le N$.

Choose $\gamma$ with $0<\gamma<\varepsilon/2$ and $\norm A^p+\gamma^p\le1$. We write $\ell_p$ as the space of the sequences
$\xi=(\xi_0,\xi_1,\dots)$ with $\xi_j\in\ell_p^n$ and $\sum_j\norm{\xi_j}^p<\infty$, and put
\[
 R(\xi_0,\xi_1,\xi_2,\dots)=(A\xi_0,\gamma\xi_0,\xi_1,\xi_2,\dots).
\]
This is the operator in the proofs of \cite[Theorem~3.1 and Lemma~4.2]{GM}. We have
\[
 \norm{R\xi}^p\le(\norm A^p+\gamma^p)\norm{\xi_0}^p+\sum_{j\ge1}\norm{\xi_j}^p\le\norm\xi^p ,
\]
so that $R$ is a contraction. The first $n$ rows of $R$
are those of $A$, and for $l\le n$ the column $Re_l$ differs from $Ae_l$ by a vector of norm $\gamma$. Hence
$\norm{(R-T_0)e_l}<\varepsilon$ and $\norm{(R-T_0)^*e_l^*}<\varepsilon$ for $1\le l\le N$.

We show that $R_{\mathbb C}$ has no eigenvalue, so that $R\notin E_{i,k}$. Let $R_{\mathbb C}\xi=\lambda\xi$. If
$\lambda=0$, then $\gamma\xi_0=0$ and $\xi_j=0$ for $j\ge1$, and hence $\xi=0$.

If $\lambda\ne0$, then $\lambda\xi_1=\gamma\xi_0$ and $\lambda\xi_{j+1}=\xi_j$ for $j\ge1$, and therefore
\[
 \xi_j=\gamma\lambda^{-j}\xi_0\qquad(j\ge1).
\]
Suppose that $\xi\ne0$. Then $\abs\lambda\le1$ by Lemma~\ref{lem:complexification}, and $\norm{\xi_j}\ge\gamma\norm{\xi_0}$
for all $j\ge1$. Since $\sum_j\norm{\xi_j}^p<\infty$, it follows that $\xi_0=0$ and hence $\xi=0$, a contradiction.

\emph{Step 3: the adjoint.} By Steps~1 and~2, the set of the $T\in\B(\ell_p)$ for which $T_{\mathbb C}$ has an eigenvalue is
meager for $\SOTs$. The same holds in $\B(\ell_q)$. By Lemma~\ref{lem:duality}, the set of the $T\in\B(\ell_p)$ for which
$(T^*)_{\mathbb C}$ has an eigenvalue is meager for $\SOTs$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:typical}]
By Theorem~\ref{thm:main} it suffices to prove each part for one topology between $\WOT$ and $\SOTs$. For (a) to (d) we take
$\SOTs$. Then (c) is Corollary~6.2 of \cite{GMM2}, where $1<p<\infty$ and the scalars are real or complex, and (d) is
Proposition~5.14 of \cite{GMM1}, where $1<p<\infty$, the scalars are complex and $M>1$ is arbitrary. For $\SOT$ and $p>2$,
(d) is Theorem~5.3 of \cite{GMM1}. For real $\ell_3$ and real $\ell_{3/2}$, (c) follows for every $\tau$ already from
\cite[Corollary~6.2 and Theorem~1.3]{GMM2}.

(a) The assertion on eigenvalues is Proposition~\ref{prop:eigen}. For the equivalence, let $\lambda\in\K$. The closure of
the range of $T-\lambda I$ consists of the vectors $x$ with $y(x)=0$ for all $y$ in the kernel of $T^*-\lambda I$. Hence
$T-\lambda I$ has dense range if and only if $\lambda$ is not an eigenvalue of $T^*$. Since $\ell_p$ is reflexive, the same
argument applies to $T^*$ in place of $T$.

(b) Grivaux, Matheron and Menet proved (b) for $\SOT$, $p>2$ and complex scalars \cite[Corollary~5.5]{GMM1}. They note it
for $\SOTs$ and complex scalars, and for $\SOT$ and real $\ell_{3/2}$, in \cite[p.~39]{GMM2}. The argument is that of
\cite[Proposition~3.8 and Corollary~5.5]{GMM1}. For $k\ge1$ let $G_k$ be the set of all $T\in\B(\ell_p)$ such that
$\norm{Tx}<1/k$ for some $x$ with $\norm x=1$. This set is open for $\SOT$, hence for $\SOTs$. It is $\SOTs$-dense, because
for every $T_0\in\B(\ell_p)$ it contains the operators $P_nT_0P_n$. They vanish at $e_{n+1}$ and converge to $T_0$ for
$\SOTs$ as $n\to\infty$. A typical $T$ therefore lies in all $G_k$, and it is injective by (a). If such a $T$ were
surjective, its inverse would be bounded by the open mapping theorem, and $\norm{Tx}\ge\norm{T^{-1}}^{-1}$ would hold for
all $x$ with $\norm x=1$. The last inequality contradicts $T\in G_k$ for large $k$.

(e) Here we take $\WOT$. Since $\ell_p$ is reflexive and separable, $\B(\ell_p)$ is compact and metrizable for $\WOT$
\cite[p.~2]{GMM2}. Let $d$ be a metric for this topology. For $k\ge1$ let $D_k$ be the set of all operators
$\frac12(T_1+T_2)$ with $T_1,T_2\in\B(\ell_p)$ and $d(T_1,T_2)\ge1/k$. The set $D_k$ is a continuous image of a compact set
and therefore closed. A contraction is an extreme point of $\B(\ell_p)$ if and only if it lies in none of the sets $D_k$. If
the extreme points are $\WOT$-dense, then the complement of every $D_k$ is open and dense, and the extreme points form a
comeager set. It remains to show that the extreme points are $\WOT$-dense.

First let $p>2$. By a result of Kan \cite[Proposition~2.6]{Kan}, recalled in \cite[p.~37]{GMM2}, a contraction $T$ of
$\ell_p$ whose norming vectors span a dense subspace is an extreme point of $\B(\ell_p)$. To see this, let
$T=\frac12(T_1+T_2)$ with contractions $T_1$ and $T_2$. If $v$ is a norming vector of $T$, then $T_1v=T_2v$, because
$\ell_p$ is strictly convex. The norming vectors span a dense subspace, and hence $T_1=T_2$. By Proposition~\ref{prop:dense}
these contractions $T$ are $\SOTs$-dense, hence $\WOT$-dense.

Now let $1<p<2$. The map $T\mapsto T^*$ is a linear isometry from the space of bounded operators on $\ell_p$ onto the space
of bounded operators on $\ell_q$. It maps the extreme points of $\B(\ell_p)$ onto the extreme points of $\B(\ell_q)$, and by
Lemma~\ref{lem:duality} it is a homeomorphism for $\WOT$. Since $q>2$, the extreme points of $\B(\ell_q)$ are $\WOT$-dense,
and therefore the extreme points of $\B(\ell_p)$ are $\WOT$-dense.
\end{proof}

By (c), a typical contraction has no norming vector, so that the contractions to which Kan's result applies form a meager
set. For real $\ell_3$ and real $\ell_{3/2}$, part (e) follows from Kan's result and \cite[Proposition~4.2 and
Theorem~1.3]{GMM2} in the same way as in the proof of (e) above.

Questions~8.2, 8.4, 8.8 and~8.10 of \cite{GMM1}, on similarity orbits, invariant subspaces, commuting compact operators and
the hypothesis of Lomonosov's theorem, are asked for $\SOT$ and for $\SOTs$. By Theorem~\ref{thm:main} the two versions of
each question have the same answer for $\ell_p$. For $p>2$ this follows already from \cite[Theorem~1.2]{GMM2}.

\section{The case of Hadamard matrices}\label{sec:remarks}

A \emph{Hadamard matrix} is an $n\times n$ matrix $H$ with entries $\pm1$ and $HH^\top=nI$.

\begin{proposition}[The matrix $L$ for a multiple of a Hadamard matrix]\label{prop:hadamard}
Let $p>2$, let $H$ be a Hadamard matrix of size $n$, and let $A=aH$ with $a>0$. As a map from $\ell_p^n$ to $\ell_p^n$, $A$
has norm $a\,n^{1-1/p}$. If $a\,n^{1-1/p}<1$ and $F(x)=\norm x_p^p-\norm{Ax}_p^p$, then $L=(1-a^pn^{p-1})^{1/p}I$ is
admissible for $F$ and has the largest value of $\abs{\det L}$, with the rows of $H$ as contact vectors.
\end{proposition}

For such $A$ the matrix \eqref{eq:form} is therefore explicit. For $n=2$ the norm of $A$ is given in
\mbox{\cite[Example~2.11]{Kan}}.

\begin{proof}
For $x\in\K^n$ we have $\norm x_p\le\norm x_2\le n^{\frac12-\frac1p}\norm x_p$, because $p>2$. Hence
\[
 \norm{Hx}_p\le\norm{Hx}_2=\sqrt n\,\norm x_2\le n^{1-\frac1p}\norm x_p .
\]
Let $h_1,\dots,h_n$ be the rows of $H$, written as columns. Then $Hh_i=ne_i$ and $\norm{h_i}_p=n^{1/p}$, so that there is
equality for $x=h_i$, and $A=aH$ has the norm $a\,n^{1-1/p}$.

Let $c=(1-a^pn^{p-1})^{1/p}$. Then $F(x)\ge c^p\norm x_p^p$, with equality for $x=h_i$. Hence $L=cI$ is admissible, and the
$h_i$ are contact vectors of $L$.

Let $L'$ be any admissible matrix. Then $\norm{L'h_i}_p^p\le F(h_i)=c^pn$, and therefore
\[
 \norm{L'h_i}_2\le n^{\frac12-\frac1p}\,\norm{L'h_i}_p\le c\sqrt n .
\]
The vectors $L'h_i$ are the columns of $L'H^\top$, and $\abs{\det H}=n^{n/2}$. By Hadamard's inequality for determinants,
\[
 \abs{\det L'}\,n^{n/2}=\abs{\det(L'H^\top)}\le\prod_{i=1}^n\norm{L'h_i}_2\le c^n\,n^{n/2} ,
\]
and hence $\abs{\det L'}\le c^n=\det L$.
\end{proof}

For example, let $p=3$, $n=2$, $H=\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$ and $a=\frac12$, and take $r=2$
in the proof of Theorem~\ref{thm:completion}. Then $L=2^{-1/3}I$, $\theta=\frac25$, $\kappa=\frac{16}5$,
$\eta=(\frac25)^{1/3}$ and $\delta=\frac12$. With $s=2^{-4/3}$ and $b=(\frac54)^{1/3}$ the matrix \eqref{eq:form} is
\[
 S=\begin{pmatrix}\frac12&\frac12&0&0\\[2pt] \frac12&-\frac12&0&0\\[1pt] s&0&\eta&0\\ 0&s&0&\eta\\ s&0&-\eta&0\\
 0&s&0&-\eta\end{pmatrix}.
\]
The eight vectors $v=(1,\pm1,\pm b,\pm b)$ span $\K^4$. They are norming for $S$, because $\eta b=2s$ and therefore
$\norm{Sv}_3^3=1+2\,(3^3+1)\,s^3=\frac92=\norm v_3^3$.


\begin{thebibliography}{99}
\hyphenpenalty=10000 \exhyphenpenalty=10000 \emergencystretch=3em

\bibitem{BFKT}
A.~Bartoszewicz, M.~Filipczak, A.~Kowalski and M.~Terepeta, \emph{On similarity between topologies}, Cent. Eur. J. Math.
\textbf{12} (2014), no.~4, 603--610. \href{https://doi.org/10.2478/s11533-013-0361-2}{doi:10.2478/s11533-013-0361-2}

\bibitem{BR}
J.~Bastero and M.~Romance, \emph{John's decomposition of the identity in the non-convex case}, Positivity \textbf{6}
(2002), no.~1, 1--16. \href{https://doi.org/10.1023/A:1012087231191}{doi:10.1023/A:1012087231191}

\bibitem{Eisner}
T.~Eisner, \emph{A ``typical'' contraction is unitary}, Enseign. Math. (2) \textbf{56} (2010), no.~3--4, 403--410.\newline
\href{https://doi.org/10.4171/LEM/56-3-6}{doi:10.4171/LEM/56-3-6}

\bibitem{EM}
T.~Eisner and T.~M\'atrai, \emph{On typical properties of Hilbert space operators}, Israel J. Math. \textbf{195} (2013),
no.~1, 247--281. \href{https://doi.org/10.1007/s11856-012-0128-7}{doi:10.1007/s11856-012-0128-7}

\bibitem{Gillet}
V.~Gillet, \emph{Similar operator topologies on the space of positive contractions}, Illinois J. Math. \textbf{69} (2025),
no.~2, 373--398. \href{https://doi.org/10.1215/00192082-11919332}{doi:10.1215/00192082-11919332}.\newline The numbers of
statements are
those of \href{https://arxiv.org/abs/2412.11587v2}{arXiv:2412.11587v2}.

\bibitem{GLMP}
Y.~Gordon, A.~E.~Litvak, M.~Meyer and A.~Pajor, \emph{John's decomposition in the general case and applications}, J.
Differential Geom. \textbf{68} (2004), no.~1, 99--119. \href{https://doi.org/10.4310/jdg/1102536711}{doi:10.4310/jdg/1102536711}

\bibitem{GM}
S.~Grivaux and \'E.~Matheron, \emph{Local spectral properties of typical contractions on $\ell_p$-spaces}, Anal. Math.
\textbf{48} (2022), no.~3, 755--778. \href{https://doi.org/10.1007/s10476-022-0168-0}{doi:10.1007/s10476-022-0168-0}.\newline
The
numbers
of statements are those of \href{https://arxiv.org/abs/2105.04635v1}{arXiv:2105.04635v1}.

\bibitem{GMM1}
S.~Grivaux, \'E.~Matheron and Q.~Menet, \emph{Does a typical $\ell_p$-space contraction have a non-trivial invariant
subspace?}, Trans. Amer. Math. Soc. \textbf{374} (2021), no.~10, 7359--7410.
\href{https://doi.org/10.1090/tran/8446}{doi:10.1090/tran/8446}. The numbers of statements are those of
\href{https://arxiv.org/abs/2012.02016v1}{arXiv:2012.02016v1}.

\bibitem{GMM2}
S.~Grivaux, \'E.~Matheron and Q.~Menet, \emph{Generic properties of $\ell_p$-contractions and similar operator topologies},
Israel J. Math. \textbf{275} (2026), no.~1, 263--321.
\href{https://doi.org/10.1007/s11856-026-2901-z}{doi:10.1007/s11856-026-2901-z}. The numbers of statements and pages are
those of
\href{https://arxiv.org/abs/2207.07938v2}{arXiv:2207.07938v2}.

\bibitem{John}
F.~John, \emph{Extremum problems with inequalities as subsidiary conditions}, in \emph{Studies and Essays Presented to
R.~Courant on his 60th Birthday, January 8, 1948}, Interscience, New York, 1948, 187--204.

\bibitem{Kan}
C.-H.~Kan, \emph{A class of extreme $L_p$ contractions, $p\ne1,2,\infty$, and real $2\times2$ extreme matrices}, Illinois J.
Math. \textbf{30} (1986), no.~4, 612--635. \href{https://doi.org/10.1215/ijm/1256064235}{doi:10.1215/ijm/1256064235}

\bibitem{Lewis}
D.~R.~Lewis, \emph{Ellipsoids defined by Banach ideal norms}, Mathematika \textbf{26} (1979), no.~1, 18--29.\newline
\href{https://doi.org/10.1112/S0025579300009566}{doi:10.1112/S0025579300009566}

\end{thebibliography}
\end{document}